\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\hypersetup{pdftitle={Commuting nonexpansive maps in L1 without common approximate fixed points},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\diam}{diam}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\one}{\mathbf 1}
\newcommand{\ul}{\mathcal U}
\newcommand{\At}{\mathcal A}

\begin{document}

\title[Commuting nonexpansive maps in $L_1$]{Commuting nonexpansive maps in $L_1$ without common approximate fixed points}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 26, 2026}
\thanks{\textbf{AI disclosure.} This paper, including all proofs, was generated entirely by AI under the contributor's supervision.
OpenAI Codex and Anthropic Claude were used for mathematical research and writing.
Claude produced the initial Lean formalization.
Codex reviewed the proofs, extended the formalization and checked the Lean project.}

\begin{abstract}
    We give a negative answer to Baillon's question on common approximate fixed points even for two commuting isometric embeddings of a weakly compact convex set in $L_1[0,1]$.
    On the order interval $0\leq f\leq 1$, a subgraph map $S$ and its complement $T=1-S$ commute and satisfy $\norm{Sf-Tf}=1$ everywhere.
    Any Lipschitz retraction of the ultrapower of this interval onto the fixed point set of either induced map must have Lipschitz constant at least three.
    We also answer a question of Kirk by constructing two commuting maps on a bounded closed convex subset of $L_1[0,1]$ which strictly decrease all positive distances and have no common approximate fixed points.
    For $k$ nonexpansive maps on a closed convex set of diameter one in a Banach space, the optimal universal bound on the infimum of the largest displacement is $1-1/k$.
    For $0<r_i\leq1$, a point moved by less than $r_i$ by each $T_i$ is guaranteed precisely when $\sum_i r_i>k-1$.
    The same criterion holds for commuting isometric embeddings, extending Graham's result for two maps.
    The main results have been verified in Lean.
\end{abstract}

\maketitle

\section{Introduction}

Let $C$ be a nonempty bounded closed convex subset of a real Banach space.
A map $T\colon C\to C$ is \emph{nonexpansive} if $\norm{Tx-Ty}\leq\norm{x-y}$ for all $x,y\in C$.
Every such map has approximate fixed points, that is, $\inf_{x\in C}\norm{Tx-x}=0$.
Indeed, for $a\in C$ and $0<s<1$ the contraction $x\mapsto(1-s)Tx+sa$ has a fixed point $x_s$, and
\begin{equation}\label{eq:afp}
    \norm{x_s-Tx_s}\leq s\diam C.
\end{equation}
Baillon asked whether two commuting nonexpansive maps $S,T\colon C\to C$ must have \emph{common} approximate fixed points~\cite[Problem~(V)]{GoeKirk2008}, \cite[Problem~16]{Goe2012}, \cite[Question~1]{Kirk2009}.
In other words, must
$$
    \inf_{x\in C}\max\{\norm{Sx-x},\norm{Tx-x}\}=0\,?
$$
Graham~\cite[Theorem~1]{Graham2026} recently gave a negative answer.
He constructed a Banach space, a closed convex subset of diameter one and two commuting isometric embeddings $S,T$ of this subset into itself such that $\norm{Sx-Tx}=1$ for every $x$.
We obtain the same separation on a weakly compact order interval in $L_1[0,1]$.

Let $\theta=(\theta_1,\theta_2)\colon[0,1]\to[0,1]\times[0,1]$ be a measurable map which carries Lebesgue measure to the product measure.
For instance, $\theta_1(t)$ and $\theta_2(t)$ may be formed by the even and the odd binary digits of $t$.
On the order interval
$$
    K=\{f\in L_1[0,1]\colon 0\leq f\leq 1\}
$$
define
\begin{equation}\label{eq:pair}
    Sf=\one_{\{\theta_2\leq f\circ\theta_1\}},
    \qquad
    Tf=1-Sf.
\end{equation}
Thus $Sf$ is the indicator of the region under the graph of $f$, transported to $[0,1]$ by $\theta$.
Alspach~\cite{Alspach1981} constructed a fixed point free isometry on a weakly compact convex subset of $L_1[0,1]$.
The subgraph construction is due to Schechtman~\cite{Schechtman1982}.
We apply to it the complementation used by Sine~\cite{Sine1982} for Alspach's map, see Sims~\cite[Examples~4.1--4.3]{Sims2001}.
Schechtman~\cite[Theorem~1]{Schechtman1982} also constructed two commuting nonexpansive maps on a weakly compact convex subset of $L_1$ such that each has a fixed point but their composition has none.
Here the two maps are separated at every point by the full diameter of their domain.

\begin{theorem}\label{thm:interval}
    The maps $S$ and $T$ in~\eqref{eq:pair} are commuting isometric embeddings of $K$ into itself and
    $$
        \norm{Sf-Tf}=1=\diam K\qquad(f\in K).
    $$
    Consequently, $\max\{\norm{Sf-f},\norm{Tf-f}\}\geq\frac12$ for every $f\in K$, with equality for the constant function $f=\frac12$.
\end{theorem}

The set $K$ is convex and weakly compact.
Indeed, in $L_2[0,1]$ the same order interval is closed, convex and bounded, and the inclusion into $L_1[0,1]$ is weak-to-weak continuous.
By a theorem of Bruck~\cite{Bruck1974}, commuting nonexpansive self-maps of a weakly compact convex set $C$ have a common fixed point if every nonexpansive self-map of $C$ has a fixed point in each nonempty closed convex set which it leaves invariant.
Thus in a weakly compact counterexample some nonexpansive map must fail to have a fixed point on a nonempty closed convex invariant subset.

Kirk~\cite[Question~2]{Kirk2009} asked what happens in Baillon's question if one or both of the maps strictly decrease all positive distances.
Graham~\cite[p.~2]{Graham2026} leaves this case open.
Burns, Lennard and Sivek~\cite[Theorem~1.1]{BuLeSi2014} constructed a single fixed point free map with this strict inequality on a weakly compact convex subset of $L_1[0,1]$.
We treat the case where both maps satisfy the strict inequality and obtain a uniform separation of their values.

\begin{theorem}\label{thm:strict}
    For every $0<\varepsilon<1$ there are a closed convex set $C\subset L_1[0,1]$ of diameter one and commuting maps $P,Q\colon C\to C$ such that
    \begin{enumerate}
        \item $\norm{Px-Py}<\norm{x-y}$ and $\norm{Qx-Qy}<\norm{x-y}$ for all distinct $x,y\in C$,
        \item $\norm{Px-Qx}\geq 1-\varepsilon$ for every $x\in C$.
    \end{enumerate}
    In particular, $\max\{\norm{Px-x},\norm{Qx-x}\}\geq\frac12(1-\varepsilon)$ for every $x\in C$.
\end{theorem}

In this situation $\norm{Px-Qx}$ cannot be constant and positive, because
$$
    \norm{P(Px)-Q(Px)}=\norm{P(Px)-P(Qx)}<\norm{Px-Qx}.
$$
The set $C$ in our proof is not weakly compact.
We do not know whether Theorem~\ref{thm:strict} holds with a weakly compact set.

For more than two maps the optimal constant is as follows.

\begin{theorem}\label{thm:kmaps}
    Let $k\geq2$.
    There are a Banach space, a closed convex subset $C$ of diameter one and commuting isometric embeddings $T_1,\ldots,T_k\colon C\to C$ such that
    \begin{equation}\label{eq:sum}
        \sum_{i=1}^k\norm{T_ix-y}\geq k-1\qquad(x,y\in C).
    \end{equation}
    In particular, $\norm{T_ix-T_jx}=1$ for $i\neq j$ and
    \begin{equation}\label{eq:kbound}
        \max_{1\leq i\leq k}\norm{T_ix-x}\geq 1-\frac1k\qquad(x\in C).
    \end{equation}
    The constant $1-1/k$ is the largest possible, even without commutativity.
\end{theorem}

For $k=2$, \eqref{eq:sum} is equivalent to the separation in Graham's theorem.
We do not know the optimal bound for three or more commuting maps in $L_1$.

The sum in~\eqref{eq:sum} also gives an exact criterion when the permitted displacement depends on the map.

\begin{corollary}\label{cor:tolerances}
    Let $k\geq2$ and $0<r_i\leq1$ for $1\leq i\leq k$.
    If $\sum_i r_i>k-1$, then for any nonexpansive self-maps $T_1,\ldots,T_k$ of a nonempty closed convex set $C$ of diameter one in a Banach space there is an $x\in C$ such that
    $$
        \norm{T_ix-x}<r_i\qquad(1\leq i\leq k).
    $$
    If $\sum_i r_i\leq k-1$, the commuting isometric embeddings in Theorem~\ref{thm:kmaps} admit no such point.
\end{corollary}

\begin{proof}
    The second assertion follows by taking $y=x$ in~\eqref{eq:sum}.
    For the first assertion put
    $$
        \delta=\frac{\sum_i r_i-(k-1)}{k},\qquad
        p_i=1-r_i+\delta.
    $$
    The $p_i$ are positive and sum to one.
    The map $H=\sum_i p_iT_i$ is a nonexpansive self-map of the set, so by~\eqref{eq:afp} there exists $x$ with $\norm{Hx-x}<\delta$.
    For every $i$ we have
    $$
        \norm{T_ix-x}\leq\sum_j p_j\norm{T_ix-T_jx}+\norm{Hx-x}
        <1-p_i+\delta=r_i.
    $$
\end{proof}

Taking all $r_i$ equal and letting their common value decrease to $1-1/k$ proves the optimality assertion of Theorem~\ref{thm:kmaps}.

Theorems~\ref{thm:interval} and~\ref{thm:strict} are proved in Sections~\ref{sec:interval} and~\ref{sec:strict}.
In Section~\ref{sec:retract} we apply Theorem~\ref{thm:interval} to a question of Wi\'snicki on fixed point sets in ultrapowers.
Section~\ref{sec:kmaps} gives the construction needed for Theorem~\ref{thm:kmaps} and Corollary~\ref{cor:tolerances}.

\section{The order interval}\label{sec:interval}

\begin{proof}[Proof of Theorem~\ref{thm:interval}]
    Write $\lambda$ for Lebesgue measure on $[0,1]$ and $\norm{\cdot}$ for the norm of $L_1[0,1]$.
    We may choose measurable representatives taking values in $[0,1]$.
    Since $\theta_1$ preserves Lebesgue measure, $Sf$ depends only on the class of $f$.
    For $f,g\in K$, the product law of $\theta$ gives
    $$
        \begin{aligned}
            \norm{Sf-Sg}&=\int_0^1\!\int_0^1\bigl|\one_{\{t\leq f(s)\}}-\one_{\{t\leq g(s)\}}\bigr|\,dt\,ds\\
            &=\int_0^1|f(s)-g(s)|\,ds=\norm{f-g}.
        \end{aligned}
    $$
    Hence $S$ and $T=1-S$ are isometric embeddings of $K$ into itself.

    Let $A\subset[0,1]$ be measurable.
    As $\theta_2>0$ almost everywhere, $S\one_A=\one_A\circ\theta_1$.
    Applying this to $A$ and to its complement gives
    \begin{equation}\label{eq:indicator}
        S(1-\one_A)=1-S\one_A.
    \end{equation}
    For $f\in K$ the function $Sf$ is an indicator.
    By~\eqref{eq:indicator},
    $$
        STf=S(1-Sf)=1-S(Sf)=TSf.
    $$
    Finally, $|Sf-Tf|=|2Sf-1|=1$ almost everywhere, so $\norm{Sf-Tf}=1$.
    Clearly $\diam K=1$.
    The remaining assertions follow from the triangle inequality and from $|Sf-\frac12|=|Tf-\frac12|=\frac12$.
\end{proof}

The commutation follows from the complement identity on the range of $S$.
The separation uses a further fact, namely that every value of $S$ is an indicator.
In particular, $S(1-f)=1-Sf$ fails for the constant function $f=\frac12$.

\begin{remark}\label{rem:alspach}
    The set $K_{1/2}=\{f\in K\colon\int f=\frac12\}$ is invariant under $S$ and $T$, so the theorem holds for it as well.
    An element of $K_{1/2}$ fixed by $S$ is the indicator of a set $A$ of measure $\frac12$ with $\theta_1^{-1}(A)=A$ up to a null set, and for $T$ the last condition reads $\theta_1^{-1}(A)=[0,1]\setminus A$.
    If $\theta_1$ is mixing, then neither map has a fixed point in $K_{1/2}$.
\end{remark}

\section{Strictly decreasing distances}\label{sec:strict}

We now let the maps act along a sequence of levels.
Mass moves to the next level in each step, and a decreasing sequence of weights makes all distances smaller.

For $g\in K$ put $\widehat Sg=1-S(1-g)$.
By~\eqref{eq:indicator}, the maps $S$ and $\widehat S$ coincide on indicators.
Both are isometric embeddings of $K$ into itself, and
\begin{equation}\label{eq:mass}
    \int Sf=\int f,\qquad \int\widehat Sg=\int g\qquad(f,g\in K).
\end{equation}
Moreover, if $f,g\in K$ and $f+g\leq1$, then
\begin{equation}\label{eq:disjoint}
    Sf+\widehat Sg\leq1,\qquad
    \norm{Sf-\widehat Sg}=\int f+\int g.
\end{equation}
Indeed, $f\leq1-g$ implies $Sf\leq S(1-g)=1-\widehat Sg$.
Thus $Sf$ and $\widehat Sg$ are indicators of disjoint sets, and the second assertion follows from~\eqref{eq:mass}.

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
    Let $w_n=1-\varepsilon+\varepsilon2^{-n}$ for $n\geq0$.
    Let $X$ be the space of all sequences $x=(f_n,g_n)_{n\geq0}$ of pairs of functions in $L_1[0,1]$ with
    $$
        \norm{x}=\frac12\sum_{n\geq0}w_n\bigl(\norm{f_n}+\norm{g_n}\bigr)<\infty.
    $$
    We may identify $X$ isometrically with $L_1[0,1]$.
    Partition $[0,1]$ up to a null set into intervals of positive length, one for each coordinate.
    On the interval of length $\ell$ assigned to $f_n$ or $g_n$, copy the function by an affine change of variable and multiply it by $w_n/(2\ell)$.
    Let $C$ be the set of all $x=(f_n,g_n)\in X$ such that
    $$
        f_n,g_n\geq0,\qquad f_n+g_n\leq1\quad(n\geq0),\qquad
        \sum_{n\geq0}\Bigl(\int f_n+\int g_n\Bigr)=1.
    $$
    The coordinate constraints are closed and convex.
    Since $w_n\geq1-\varepsilon>0$, the total integral defines a continuous linear functional on $X$, so $C$ is closed and convex.
    The map sending $x$ to the sequence of its level masses $\int f_n+\int g_n$ is bounded and linear from $X$ to $\ell_1$.
    The image of $C$ contains all the unit vectors of $\ell_1$.
    They have no weak cluster point, since the coordinate functionals force such a point to be zero whereas the sum of the coordinates is always one.
    Thus $C$ is not weakly compact.
    As $w_n\leq1$, its diameter is at most one.
    The points with $(f_0,g_0)=(1,0)$ and $(f_0,g_0)=(0,1)$, and with all other coordinates equal to zero, are at distance one.

    For $x=(f_n,g_n)\in C$ let $Px$ and $Qx$ have the coordinates
    $$
        \begin{gathered}
            (Px)_0=(Qx)_0=(0,0),\\
            (Px)_{n+1}=(Sf_n,\widehat Sg_n),\qquad
            (Qx)_{n+1}=(\widehat Sg_n,Sf_n)\qquad(n\geq0).
        \end{gathered}
    $$
    These are points of $C$ by~\eqref{eq:mass} and~\eqref{eq:disjoint}.
    Since $S$ and $\widehat S$ agree on indicators and map $0$ to $0$, we have $PQx=QPx$.
    More precisely, both points have the coordinates $(0,0)$ at the levels $0$ and $1$ and $(S\widehat Sg_n,SSf_n)$ at the level $n+2$.

    For distinct $x=(f_n,g_n)$ and $y=(f_n',g_n')$ in $C$ we obtain
    $$
        \norm{Px-Py}=\frac12\sum_{n\geq0}w_{n+1}\bigl(\norm{f_n-f_n'}+\norm{g_n-g_n'}\bigr)<\norm{x-y},
    $$
    because $w_{n+1}<w_n$.
    The same computation applies to $Q$.
    Finally, by~\eqref{eq:disjoint},
    $$
        \norm{Px-Qx}=\sum_{n\geq0}w_{n+1}\norm{Sf_n-\widehat Sg_n}
        =\sum_{n\geq0}w_{n+1}\Bigl(\int f_n+\int g_n\Bigr)\geq1-\varepsilon.
    $$
    The last assertion of the theorem follows from the triangle inequality.
\end{proof}

\section{Fixed point sets in ultrapowers}\label{sec:retract}

Wi\'snicki~\cite[p.~170]{Wi2002} asked whether the fixed point set of the map induced by a nonexpansive map in an ultrapower is always a nonexpansive retract of the corresponding domain.
If this holds for one of two commuting nonexpansive maps, then they have common approximate fixed points~\cite[Theorem~11]{Kirk2009}, \cite[Corollary~3.3]{Wi2003}.
So every counterexample to Baillon's question gives a negative answer.
By Theorem~\ref{thm:interval} this happens already for the order interval in $L_1[0,1]$, and there the argument is very short.

Let $\ul$ be a free ultrafilter on $\mathbb N$, and let $K^{\ul}$ be the set of all classes $[f_n]$ of sequences in $K$ in the ultrapower $L_1[0,1]^{\ul}$, with the norm $\norm{[f_n]}=\lim_{\ul}\norm{f_n}$.
The set $K^{\ul}$ is convex.
It is closed because a class $[f_n]$ in its closure satisfies $\lim_{\ul}\operatorname{dist}(f_n,K)=0$, so choosing $g_n\in K$ with $\norm{f_n-g_n}\leq\operatorname{dist}(f_n,K)+1/(n+1)$ gives $[f_n]=[g_n]$.
Write $S^{\ul}[f_n]=[Sf_n]$ and $T^{\ul}[f_n]=[Tf_n]$.

\begin{corollary}\label{cor:ultra}
    The set $\Fix(S^{\ul})$ is nonempty and is not a nonexpansive retract of $K^{\ul}$.
    The same is true for $\Fix(T^{\ul})$.
\end{corollary}

\begin{proof}
    For either map, a sequence of approximate fixed points with displacements tending to zero exists by~\eqref{eq:afp} and represents a fixed point in the ultrapower.
    Suppose that $R\colon K^{\ul}\to\Fix(S^{\ul})$ is a nonexpansive retraction.
    By commutativity, $T^{\ul}$ maps $\Fix(S^{\ul})$ into itself.
    Hence for every $z\in K^{\ul}$
    $$
        \norm{z-T^{\ul}Rz}\geq\norm{Rz-RT^{\ul}Rz}=\norm{S^{\ul}Rz-T^{\ul}Rz}=1.
    $$
    This contradicts~\eqref{eq:afp} for the nonexpansive map $T^{\ul}R\colon K^{\ul}\to K^{\ul}$.
    The roles of $S$ and $T$ can be interchanged.
\end{proof}

The centre of the order interval gives a stronger bound.
The argument is related to the lower bound for Lipschitz retractions of a ball onto its sphere, see~\cite[p.~5]{Goe2012}.

\begin{corollary}\label{cor:lip}
    Every Lipschitz retraction of $K^{\ul}$ onto $\Fix(S^{\ul})$ or onto $\Fix(T^{\ul})$ has Lipschitz constant at least three.
\end{corollary}

\begin{proof}
    Let $R$ be a retraction onto $\Fix(S^{\ul})$ with Lipschitz constant $L<3$ and put $D=T^{\ul}R$.
    As in the preceding proof, $Dz\in\Fix(S^{\ul})$ and
    $$
        1=\norm{Rz-Dz}=\norm{Rz-RDz}\leq L\norm{z-Dz}.
    $$
    Let $c$ be the class of the constant function $\frac12$.
    We have $\norm{w-c}\leq\frac12$ for all $w\in K^{\ul}$.
    The map
    $$
        Hz=\tfrac13 Dz+\tfrac23 c
    $$
    has Lipschitz constant at most $L/3$ and satisfies $\norm{Hz-Dz}\leq\frac13$.
    Thus $1\leq L(\norm{z-Hz}+\frac13)$ for every $z\in K^{\ul}$.
    Taking approximate fixed points of $H$ gives $1\leq L/3$, a contradiction.
    Interchanging $S$ and $T$ proves the other assertion.
\end{proof}

We do not assert that a Lipschitz retraction exists.

\section{More than two maps}\label{sec:kmaps}

We now prove Theorem~\ref{thm:kmaps}.
Fix $k\geq2$.
Let $X$ be the set of all formal expressions obtained from one symbol $o$ by finitely many applications of the operations $T_1,\ldots,T_k$ and of convex combinations.
We identify $T_iT_jx$ with $T_jT_ix$ and apply the usual rules for convex combinations.
Thus every element of $X$ is a unique convex combination, with positive coefficients, of distinct \emph{atoms}, that is, of $o$ and expressions of the form $T_ix$.
In other words, $X$ is the set of finitely supported probability measures on the set $\At$ of atoms.
An element which is not an atom is called a \emph{mixture}.
For $u=(u_1,\ldots,u_k)$ with nonnegative integer entries put $T^u=T_1^{u_1}\cdots T_k^{u_k}$ and $|u|=u_1+\cdots+u_k$.
Let $e_1,\ldots,e_k$ be the unit vectors.
Each atom can be written in exactly one way as $T^u\alpha$, where $\alpha$ is $o$ or a mixture.
Consequently, each $T_i$ is injective, and if $i\neq j$ and $T_ix=T_jy$, then $x=T_jz$ and $y=T_iz$ for some $z\in X$.

We extend each pseudometric $\rho\colon\At\times\At\to[0,1]$ to $X$ by the transport cost
$$
    \rho(x,y)=\min_\pi\sum_{a,b\in\At}\pi(a,b)\rho(a,b),
$$
where $\pi$ runs over the couplings of $x$ and $y$.
This is a pseudometric on $X$ and the minimum is attained.
If $a$ is an atom, then the only coupling of $a$ and $y$ is the product, so $\rho(a,\cdot)$ is affine on $X$.

\begin{lemma}\label{lem:metric}
    There is a pseudometric $d\colon\At\times\At\to[0,1]$ such that $d(o,a)=1$ for each atom $a\neq o$ and such that its extension to $X$ satisfies, for all $x,y\in X$ and $i\neq j$,
    \begin{align}
        d(T_ix,T_iy)&=d(x,y),\label{eq:same}\\
        d(T_ix,T_jy)&=\min\Bigl\{1,\inf_{z\in X}\bigl(d(x,T_jz)+d(T_iz,y)\bigr)\Bigr\}.\label{eq:cross}
    \end{align}
\end{lemma}

\begin{proof}
    Let $d_0$ be the discrete metric on $\At$.
    Given $d_n$, let $d_{n+1}$ be the largest pseudometric on $\At$ with values in $[0,1]$ such that $d_{n+1}(T_ix,T_iy)\leq d_n(x,y)$ for all $i$ and all $x,y\in X$.
    Thus $d_{n+1}(a,b)$ is the minimum of $1$ and the infimum of the costs of all chains from $a$ to $b$.
    A chain consists of finitely many steps, a step of index $i$ leads from an atom $T_ix$ to an atom $T_iy$, and its cost is $d_n(x,y)$.
    No chain with at least one step starts at $o$, so $d_{n+1}(o,a)=1$ for $a\neq o$.
    We claim that for all $n\geq0$, $x,y\in X$ and $i\neq j$
    \begin{align}
        d_{n+1}(T_ix,T_iy)&=d_n(x,y),\label{eq:samen}\\
        d_{n+1}(T_ix,T_jy)&=\min\Bigl\{1,\inf_{z\in X}\bigl(d_n(x,T_jz)+d_n(T_iz,y)\bigr)\Bigr\}.\label{eq:crossn}
    \end{align}
    The inequalities $\leq$ follow from the definition, the second one from the chain which passes through $T_iT_jz=T_jT_iz$.
    For the converse we use two properties of $d_n$.
    \begin{enumerate}
        \item[(a)] The number $d_n(T_iw,T_iw')$ does not depend on $i$.
        \item[(b)] If $i\neq l$, $d_n(T_iw,T_lw')<1$ and $\delta>0$, then there is $z\in X$ such that for all $j$
        $$
            d_n(T_jw,T_jT_lz)+d_n(T_jT_iz,T_jw')\leq d_n(T_iw,T_lw')+\delta.
        $$
    \end{enumerate}
    For $n=0$, (a) is clear.
    In (b) we have $T_iw=T_lw'$, so $w=T_lz$ and $w'=T_iz$ for some $z$, and the left-hand side is zero.
    For $n\geq1$ both properties follow from~\eqref{eq:samen} and~\eqref{eq:crossn} with $n-1$ in place of $n$.

    Consider a chain of cost less than one from $T_ix$ to $T_iy$ or to $T_jy$.
    Adding steps of cost zero, we may assume that its first index is $i$ and its last index is $i$ or $j$, respectively.
    Two consecutive steps with the same index can be replaced by one step, by the triangle inequality for $d_n$.
    Suppose that three consecutive steps have indices $i',j',l'$ with $i'\neq j'\neq l'$.
    They lead from some $T_{i'}p$ to $T_{i'}T_{j'}w$, then to $T_{j'}T_{l'}w'$ and to some $T_{l'}q$, and their cost is
    $$
        c=d_n(p,T_{j'}w)+d_n(T_{i'}w,T_{l'}w')+d_n(T_{j'}w',q).
    $$
    If $l'=i'$, then $c\geq d_n(p,q)$ by (a), and the three steps can be replaced by one step of index $i'$.
    If $l'\neq i'$, then (b) with $j=j'$ and the triangle inequality give, for some $z$,
    $$
        c+\delta\geq d_n(p,T_{l'}T_{j'}z)+d_n(T_{i'}T_{j'}z,q).
    $$
    So the three steps can be replaced by two steps with indices $i',l'$ at an arbitrarily small additional cost.
    These operations preserve the first and the last index and decrease the number of steps.
    For a chain of $m$ steps and cost $c_0<1$, take $\delta=\eta/m$ throughout, where $0<\eta<1-c_0$.
    The total increase is at most $\eta$, so each intermediate chain still has cost less than one.
    We end with a single step of index $i$, or with two steps of indices $i,j$.
    Letting $\eta$ decrease to zero proves~\eqref{eq:samen} and~\eqref{eq:crossn}.

    Clearly $d_1\leq d_0$, and by induction $d_{n+1}\leq d_n$ for all $n$.
    Let $d=\lim_nd_n$ on $\At$.
    For fixed $x,y\in X$ the transport costs $d_n(x,y)$ decrease to $d(x,y)$, because only finitely many atoms are involved.
    Passing to the limit in~\eqref{eq:samen} and~\eqref{eq:crossn}, where infima over $n$ and $z$ can be interchanged, we obtain~\eqref{eq:same} and~\eqref{eq:cross}.
\end{proof}

From now on $d$ is as in Lemma~\ref{lem:metric}.
Vectors $u,v$ as above are called \emph{disjoint} if $u_iv_i=0$ for all $i$.

\begin{lemma}\label{lem:words}
    Let $u,v\neq0$ be disjoint and $x,y\in X$.
    Then
    \begin{equation}\label{eq:words}
        d(T^ux,T^vy)=\min\Bigl\{1,\inf_{z\in X}\bigl(d(x,T^vz)+d(T^uz,y)\bigr)\Bigr\}.
    \end{equation}
    Consequently, if $x=\sum_s\lambda_sx_s$ and $y=\sum_s\lambda_sy_s$ are convex combinations in $X$, then
    \begin{equation}\label{eq:concave}
        d(T^ux,T^vy)\geq\sum_s\lambda_sd(T^ux_s,T^vy_s).
    \end{equation}
    If moreover $x=o$ or $y=o$, then $d(T^ux,T^vy)=1$.
\end{lemma}

\begin{proof}
    The inequality $\leq$ in~\eqref{eq:words} follows from~\eqref{eq:same} and the triangle inequality.
    We prove the converse by induction on $|u|+|v|$.
    If $|u|=|v|=1$, then it is~\eqref{eq:cross}.
    Otherwise, by symmetry, let $u=u'+e_i$ with $u'\neq0$, and let $d(T^ux,T^vy)<1$ and $\delta>0$.
    The induction hypothesis for the pairs $(e_i,v)$ and $(u',v)$ gives $w,z\in X$ such that
    $$
        \begin{aligned}
            d(T^ux,T^vy)+\delta&\geq d(T^{u'}x,T^vw)+d(T_iw,y),\\
            d(T^{u'}x,T^vw)+\delta&\geq d(x,T^vz)+d(T^{u'}z,w).
        \end{aligned}
    $$
    Since $d(T^{u'}z,w)=d(T^uz,T_iw)$, adding these inequalities we get
    $$
        d(T^ux,T^vy)+2\delta\geq d(x,T^vz)+d(T^uz,y).
    $$

    For a fixed $z$ the sum in~\eqref{eq:words} is affine in $(x,y)$, because $T^vz$ and $T^uz$ are atoms.
    Its value at $(x_s,y_s)$ is at least $d(T^ux_s,T^vy_s)$, and these numbers do not exceed one.
    This proves~\eqref{eq:concave}.
    The last assertion holds since $d(o,T^vz)=d(T^uz,o)=1$ for all $z$.
\end{proof}

\begin{lemma}\label{lem:sum}
    For all $x,y\in X$ we have $D(x,y):=\sum_{i=1}^kd(T_ix,y)\geq k-1$.
\end{lemma}

\begin{proof}
    Count one symbol for $o$, one for each application of $T_i$ and one for each mixture, counting its constituent atoms recursively in the unique representation above.
    Suppose that the assertion is false, and choose $x,y$ with $D(x,y)<k-1$ for which the total number of symbols in $x$ and $y$ is minimal.
    We shall show that $D(x,y)$ is at least $k-1$ or at least a weighted mean of values of $D$ at pairs with fewer symbols.
    This is a contradiction.

    Each $T_ix$ is an atom, so $D(x,\cdot)$ is affine.
    Hence $y$ is an atom.
    As $D(x,o)=k$, we have $y=T^v\beta$ with $v\neq0$, where $\beta$ is $o$ or a mixture.
    Write also $x=T^u\alpha$, where $\alpha$ is $o$ or a mixture and $u$ may be zero.
    If $x=T_lx'$ and $y=T_ly'$ for some $l$, then $D(x,y)=D(x',y')$ by~\eqref{eq:same}.
    So $u$ and $v$ are disjoint.
    The terms of $D(x,y)$ are
    \begin{equation}\label{eq:terms}
        d(T_ix,y)=
        \begin{cases}
            d(T^{u+e_i}\alpha,T^v\beta),&v_i=0,\\
            d(T^u\alpha,T^{v-e_i}\beta),&v_i>0.
        \end{cases}
    \end{equation}

    \emph{The case $u\neq0$.}
    If $\beta=o$, then all terms are equal to one by Lemma~\ref{lem:words}, or because $T^u\alpha$ is an atom different from $o$ if $v=e_i$.
    If $\beta=\sum_b\beta_bb$ is a mixture, we apply~\eqref{eq:concave} to its decomposition into atoms, keeping $\alpha$ fixed.
    If $v=e_i$, then the $i$-th term is $d(T^u\alpha,\beta)$, which is affine in $\beta$.
    Hence $D(x,y)\geq\sum_b\beta_bD(x,T^vb)$.

    \emph{The case $u=0$, $\alpha=o$.}
    All terms in~\eqref{eq:terms} are equal to one except possibly the one with $v=e_i$.
    So $D(x,y)\geq k-1$.

    \emph{The case where $u=0$, $\alpha=\sum_a\alpha_aa$ is a mixture and $|v|\geq2$.}
    The terms with $v_i>0$ are affine in $\alpha$, because $T^{v-e_i}\beta$ is an atom.
    By~\eqref{eq:concave} for the other terms, $D(x,y)\geq\sum_a\alpha_aD(a,y)$.

    \emph{The case where $u=0$, $\alpha$ is a mixture and $v=e_j$.}
    Let $\pi$ be a coupling of $\alpha$ and $\beta$ with $d(\alpha,\beta)=\sum_{a,b}\pi(a,b)d(a,b)$.
    This is the term with $i=j$.
    By~\eqref{eq:concave} for the other terms, $D(x,y)\geq\sum_{a,b}\pi(a,b)D(a,T_jb)$.
    Here even when $\beta=o$ the number of symbols decreases, since $\alpha$ is a mixture.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kmaps}]
    For a finitely supported signed measure $\nu$ of total mass zero on $\At$, take the infimum of $\sum_{a,b}c_{ab}d(a,b)$ over the finite representations
    $$
        \nu=\sum_{a,b}c_{ab}(\delta_a-\delta_b),\qquad c_{ab}\geq0.
    $$
    This defines a seminorm, and its value at $x-y$ is $d(x,y)$.
    Indeed, each coupling gives such a representation.
    Conversely, decompose the finite flow $(c_{ab})$ into cycles and paths from surplus to deficit atoms.
    Discard the cycles and replace each path by its endpoints at no increase in cost, by the triangle inequality.
    Adding the common mass of $x$ and $y$ on the diagonal gives a coupling.
    Quotient by the null space of the seminorm and denote the completion by $E$.
    The map $x\mapsto x-o$ induces an affine map $\iota\colon X\to E$ with $\norm{\iota(x)-\iota(y)}=d(x,y)$.
    Let $C$ be the closure of $\iota(X)$.
    It is a convex set of diameter one, because $d\leq1$ and $d(o,T_1o)=1$.
    By~\eqref{eq:same}, the maps $\iota(x)\mapsto\iota(T_ix)$ are well defined and extend to commuting isometric embeddings of $C$ into itself, denoted again by $T_1,\ldots,T_k$.
    Lemma~\ref{lem:sum} gives~\eqref{eq:sum} on $\iota(X)$ and, by continuity, on $C$.

    For $y=T_jx$ the $j$-th term in~\eqref{eq:sum} vanishes and the other ones are at most one, so all of them are equal to one.
    For $y=x$ we obtain~\eqref{eq:kbound}.
    The optimality was proved in the introduction.
\end{proof}

\section*{Formal verification}

The Lean~4 project uses mathlib and proves Theorems~\ref{thm:interval}--\ref{thm:kmaps} and Corollaries~\ref{cor:tolerances}, \ref{cor:ultra} and~\ref{cor:lip} using only the standard axioms of Lean.
The source code is available on GitHub in the \href{https://github.com/slawomir-borzdynski/commuting-nonexpansive-l1/tree/980342b5ec1977061c53cc0d08dc6849c331b93a}{\texttt{commuting-nonexpansive-l1}} repository.
For Theorem~\ref{thm:interval} the formalization gives both the existence of a suitable $\theta$ and the formulas and conclusions for every such $\theta$, including equality at the constant function $\frac12$.
In Theorem~\ref{thm:kmaps} the formal proof uses compact families of test functions, following Graham's \href{https://github.com/6/clank-lab/tree/commuting-isometries-v1/results/commuting-isometries}{formalization} of the case $k=2$~\cite{Graham2026}.
The transport argument in Section~\ref{sec:kmaps} and Remark~\ref{rem:alspach} have not been formalized.

\end{document}